%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,array,tabularx,placeins,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\providecommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={Spatial noise, modular electric-flux memory, and local identification of weak noise sources},pdfauthor={Rongzhen Dai}}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}\newcommand{\ZZ}{\mathbb Z}\newcommand{\dd}{\mathrm d}\newcommand{\KL}{\mathrm{KL}}\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\title{Spatial noise, modular electric-flux memory, and local identification of weak noise sources}
\author{Rongzhen Dai\\\small Independent Researcher, Yangzhou, Jiangsu, China\\\small \href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}}
\date{}
\maketitle
\begin{abstract}
How long can a lattice electric field retain a record when noise preserves every local charge? For state-independent symmetric circulations on a periodic row of nine sites, concentrating a fixed total noise rate at one site extends the longest modular memory time by a factor of about $4{,}996$ relative to uniform noise. Distributing just $10\%$ of the rate uniformly caps the gain at ten for any row length $L\ge3$. For these dynamics, we prove that every slowest nonconstant phase of the binary record modulo $2^L-1$ has a signed power of two as its index. A sitewise inequality reduces the search to $L$ conjugate pairs for any nonnegative rate profile of positive total weight.

A different phase distinguishes two possible weak-source locations in a thermal lattice. At dimensionless inverse temperature one, we take $L=3k$, a source of rate $\gamma$ at zero and a source of rate $r=\gamma/4^k$ at $+k$ or $-k$. With independent Gibbs starts and the stated measurement precision, two snapshots per trial of five consecutive edges suffice for both error probabilities to fall below $5\%$ without row background ($k\ge3$). For $k\ge5$, with background rate $\eta$ at both candidates and at most $\eta$ elsewhere, independent calibration achieves the optimal trajectory-time order $(r+\eta)/r^2$.
\end{abstract}


\section{Introduction}
On a lattice, circulating electric field around an elementary square (a plaquette) changes the field on its four edges but leaves the net outgoing field, and hence the Gauss charge, unchanged at every vertex \cite{Maggs}. How much can the field remember once such circulations occur at random? For state-independent symmetric jumps, redistributing the same total noise on a nine-site row changes the longest lifetime of a modular record by a factor of about $4{,}996$. Yet if each site receives at least its share of a uniform component carrying a tenth of the total rate, no redistribution of the remainder can yield more than a tenfold gain over uniform noise. This limit holds for every row length $L\ge3$.

The record arises from an oriented internal move. Adding two circulations at one plaquette and subtracting one at its right neighbor preserves a sum with binary weights $I$ modulo $M=2^L-1$ on a periodic row. An ordinary circulation at site $x$ changes $I$ by $\pm2^x$. A phase $\exp(2\pi i nI/M)$ therefore sees the same event as a small rotation or a nearly half-circle jump, depending on its index $n$. For storage we seek the nonconstant phase with the longest lifetime, defined as the reciprocal of its exponential decay rate. For diagnosis we seek a phase that responds strongly to a weak source at one candidate site and weakly to the other.

For storage, the apparent search over $2^L-2$ nonconstant phases reduces to $L$ conjugate pairs. Write an index in signed binary form with nonadjacent nonzero digits. Whenever it has several such digits, its phase loss at each site strictly exceeds the average loss of the corresponding single-digit phases. The same comparison survives every nonnegative weighting of the sites with positive total rate. It excludes all multi-digit competitors, even when most sites are noiseless, the modulus is composite or several single powers tie. The argument depends on the binary weights. We give a counterexample in every higher integer base.

For diagnosis, consider a strong source of rate $\gamma$ at zero and a weak source of rate $r=\gamma/4^k$ at either $+k$ or $-k$ on a row of length $L=3k$. Reflection preserves the total noise and its spatial autocorrelation. At $k=3$ it changes the longest modular lifetime by a factor of about $31$ because the weights keep their orientation. Index one gives a slowest phase in both layouts. We use index $2^{k-1}$ to make a weak event at $-k$ move the label by almost half a turn. In the thermal model, the full row cancels internal moves exactly. Observing the five consecutive vertical edges with the largest weights leaves a remainder controlled by equilibrium field fluctuations, even for arbitrarily fast finite internal rates common to both layouts.

With background noise we compare two groups of independent trials at dimensionless inverse temperature one. The unknown group has the weak source on. For the reference group we turn off only that source, keeping the common dynamics and measurement rules fixed. Each group supplies $N$ independent Gibbs starts and $N$ windows of duration $T$. We count a hit when the circular distance between the two endpoint labels reaches $2^L/4$ or more. We select $-k$ if the unknown hit fraction exceeds the reference fraction by more than $0.207rT$. The total trajectory time is $2NT$, excluding preparation and readout. For the specified background this local test attains the order required even by an observer of the full physical trajectory.

Spatially varying symmetry charges and constrained dynamics have been studied in spin systems and gauge constructions \cite{Sala,Hu,Lian,Delfino,Li,Han}. In the periodic spin breakdown model, Hu, Han and Lian already identify the powers-of-two charge modulo $2^L-1$ (Ref.~\cite{Hu}, Eq.~(2)). Their ground-state autocorrelations and proposed storage mechanism rely on restricted transitions between charge sectors (the fourth figure and accompanying discussion of their paper). Our question instead concerns decay and source localization under explicit spatially varying noise rates. Rubin proves finite-range approximations to conserved observables represented by products of local matrices, and bounds memory times under spatially distributed reset noise (Ref.~\cite{Rubin}, Theorem~3.1 and Secs.~7--10), including an inverse-noise-rate limitation (Proposition~8.1). Here the observable is an electric-field phase, and the thermal readout is governed by an interacting two-dimensional Gibbs distribution and oriented plaquette-loop proposals rather than resets acting on initial segments of a chain.

In probability theory, Hough studies mixing for uniform power-of-two steps on prime-order cycles \cite{Hough}, and recurrence-generated walks give related Fourier estimates \cite{Stanley}. General spectral formulas and sharp bounds for circular translation-invariant generators are known \cite{Bolanos}. The accompanying corrigendum completes the acknowledgements \cite{BolanosCorr}. Signed binary digits with no neighboring nonzero digits are also classical (Preparata, Ref.~\cite{Preparata}, Theorems~1--3; Clark and Liang, Ref.~\cite{Clark}, Theorems~3.1--3.2 and 4.1). The question here is which indices minimize a spatially weighted phase loss. Minimizing the number of nonzero digits alone does not compare these losses. Rate allocation on graphs and inference from partial Markov observations are established problems \cite{Sun,Amrein}. Our model supplies explicit lifetime and local-measurement guarantees for these two tasks.

Two related studies by the author share parts of this setting. One compares the transient response to local rate increases under Metropolis and Barker dynamics on the same lattice. The other studies stripe survival and uses a modular phase and its high-temperature decay formula for selected layouts in bases $q\ge3$. The questions here are which phases are slowest for every binary rate profile and how much local observation suffices to discriminate the two weak-source locations at equilibrium.

\section{Model and observables}
Let $L\ge3$. On an $L\times L$ square torus, the oriented sum of outgoing edge fields at a vertex is its lattice divergence (Gauss charge). Fix all these charges and the fluxes around the two noncontractible cycles (winding). Write $E=E^{(0)}+C^\mathsf{T}h$, where $C$ is the oriented face-edge boundary matrix: $C^\mathsf{T}h$ adds neighboring face circulations to the reference field $E^{(0)}$. Equivalently, the contribution to an oriented edge is the signed difference of the heights of its two adjacent faces, the discrete curl of $h$. The integer heights $h$ on the square faces (plaquettes) are defined up to a common shift. Let $P_{x,y}$ translate the corresponding height by one. The elementary move and the oriented composite move act as translations; their inverses subtract the corresponding circulation. The electric energy and the composite move are
\begin{equation}
 H_E=\frac U2\sum_e E_e^2,\qquad R_{x,y}=P_{x,y}^{\,2}P_{x+1,y}^{-1},\quad U>0 .
\end{equation}
For a fixed row (suppress $y$), set $M=2^L-1$, $I=\sum_x2^xh_x\bmod M$ and $W_n=e^{2\pi i nI/M}$. Both the common height shift and $R$ preserve $I$: a composite update changes the weighted sum by $2\cdot2^x-2^{x+1}=0$ modulo $M$, including across the periodic seam. Orient vertical edges by $E_v(x)-E_v^{(0)}(x)=h_{x-1}-h_x$. Summing with weights $2^x$ gives $\sum_x2^xh_x-Mh_{L-1}$. Thus
\begin{equation}\label{edge}
 W_n=\exp\!\left[\frac{2\pi i n}{M}\sum_{x=0}^{L-1}2^x(E_v(x)-E_v^{(0)}(x))\right].
\end{equation}
Equation~\eqref{edge} gives the phase directly from edge fields, without fixing a common height offset. Figure~\ref{fig:geom} illustrates the circulation rule, the reflected source positions and the five measured edges used below.
\begin{figure}[!htbp]\centering\includegraphics[width=\linewidth]{geometry.pdf}\caption{Measured row of a $15\times15$ periodic height lattice, $k=5$, with $E^{(0)}=0$. Here $D=2^L$, $n=2^{k-1}$ and $c_x=n2^x\bmod(2^L-1)$. The strong site and candidate weak sites are marked on faces. Blue vertical edges carry the displayed five largest weights; the shaded pair illustrates the internal update $R$ with height increments $(+2,-1)$. Schematic generated from the specified geometry using AI-assisted code (see AI Use Disclosure).}\label{fig:geom}\end{figure}

The two rate models below use the same circulation updates. First consider state-independent symmetric jumps: ordinary $P_x^{\pm1}$ occurs at directional rate $\gamma_x$, and composite moves can have arbitrary finite rates. The full integer-field walk need not possess a normalizable stationary law; its finite row record has a well-defined decay spectrum. This is also the formal $b\to0$ acceptance limit of the second model. For a thermal bath, restrict to the zero-charge, zero-winding sector, with $E^{(0)}=0$, and use the Gibbs distribution $\pi_b(E)\propto e^{-b\sum_eE_e^2/2}$, with inverse temperature $\beta$ and dimensionless parameter $b=\beta U>0$. Each ordinary or composite proposal is accepted with probability $\min(1,e^{-\beta\Delta H_E})$. The resulting classical dynamics obeys detailed balance. Rates in the thermal model are attempt rates per direction, before acceptance. Additional common channels are reversible with respect to $\pi_b$, preserve the measured full-row modular label, and have finite total rates. Ordinary circulation updates off the measured row leave its heights and vertical edges unchanged and therefore preserve its modular label. Such updates can be included among the channels shared by both layouts. The ordinary proposal clocks are independent Poisson processes with state-independent intensities. The energy is stationary in the thermal model; symmetric unconditional jumps instead inject energy.

\noindent\textit{Calculation and verification.} We used ChatGPT to explore the phase inequalities and to develop and debug the simulations, verification scripts and plotting routines. The checks include rederivation, finite-spectrum enumeration for the binary comparison, exact-rational evaluation of the small-lattice probability bounds and a separate recount of the readouts from the saved fields. The figures use the lattice geometry, analytical bounds and recorded numerical data.

\section{Exact memory selection}
For the state-independent dynamics, $\mathcal L^\dagger$ denotes the generator acting on observables: each ordinary jump contributes $\gamma_x[W_n(P_x E)+W_n(P_x^{-1}E)-2W_n(E)]$. The composite moves leave $W_n$ unchanged. Hence
\begin{equation}\label{rates}
 \mathcal L^\dagger W_n=-\Gamma_nW_n,\qquad \Gamma_n=4\sum_x\gamma_x\sin^2(\pi n2^x/M).
\end{equation}
Thus every phase has an exact exponential mean decay for any initial state. These phase functions $W_n$ are the Fourier characters of the cyclic record group $\ZZ/M\ZZ$; the index $n$ labels a mode, and a single-power mode has $n$ equal to a signed power of two modulo $M$. The same modular equation holds for unitary translations treated as random quantum jumps and any internal Hamiltonian commuting with the phases; our thermal analysis below is classical. Let $G=\sum_x\gamma_x>0$. Define $K_d=4\sin^2(\pi 2^{L-1-d}/M)$ and $F(a)=\sum_{d=0}^{L-1}4^{-d}\gamma_{a-d}$, with cyclic indices.
\begin{theorem}[Weighted spectral selection]\label{thm:spectrum}
For every nonnegative spatial profile with $G>0$, all minimizers of $\Gamma_n$ over $n\ne0\bmod M$ are precisely the indices $n=\pm 2^{L-1-a}$ of single-power phase modes for which $S(a)=\sum_{d=0}^{L-1} K_d\gamma_{a-d}$ is minimal. In particular, writing $\Delta=\min_{n\ne0}\Gamma_n$ and $F_*=\min_aF(a)$,
\begin{equation}
\begin{gathered}
\Delta=\min_a S(a),\\
4\cos^2(\pi/(2M))F_*\le\Delta\le\frac{\pi^2F_*}{(1-2^{-L})^2}.
\end{gathered}
\end{equation}
The selector reduces the number of candidate modes from $2^L-2$ to $L$ (up to conjugation); the $L$ candidate rates can be evaluated in $O(L\log L)$ arithmetic operations by cyclic convolution.
\end{theorem}
Appendix~\ref{app:spectrum} proves the result using a strict pointwise inequality before multiplying by the rate profile. Numerical comparisons of nearly equal candidate rates require appropriate precision. At fixed $G$,
\begin{equation}\label{extrema}
G K_{L-1}\le\Delta\le \frac{G}{L}\sum_d K_d .
\end{equation}
The left bound also follows by rescaling Proposition~10 of Ref.~\cite{Bolanos}: every allowed binary step is coprime to $M$, and their Remark~11 gives the one-step extremum. Their general upper bound for connected, translation-invariant walks on a circle (Proposition~13) is $2GM/(M-1)$; the upper bound in Eq.~\eqref{extrema} instead exploits the binary support. Within the present rate family, the left equality holds only for single-site noise, the right only for uniform noise. Indeed $K_d$ decreases strictly; the lower equality requires the unique smallest kernel coefficient. Averaging $S$ gives the upper inequality. Equality requires constant $S$; at every nontrivial $L$th root $z$, $\Re[(1-z)\sum_d K_dz^d]=\sum_{d=1}^{L-1}(K_{d-1}-K_d)(1-\Re z^d)>0$, so the kernel convolution has no nonconstant zero Fourier modes. Hence the uniform profile is necessary. The ratio of lifetimes between the two extrema is $\sum_dK_d/(LK_{L-1})=\Theta(4^L/L)$; for $L=9$ it is $4996.28$. If at least a fraction $f_{\rm floor}$ of the total rate is uniform, the maximal lifetime advantage becomes $[f_{\rm floor}+(1-f_{\rm floor})LK_{L-1}/\sum_dK_d]^{-1}\le1/f_{\rm floor}$. The geometry of the ordinary noise thus determines the lifetime, but an extended floor limits the advantage.

A useful writing operation is one unit plaquette loop at the selected $a$: it rotates the phase by $\pi+\pi/M$ (or its negative). For any field, averaging the electric-energy changes of the two write directions gives $2U$, since a unit plaquette circulation has squared norm four. At least one direction costs at most $2U$ and gives phase contrast $2\cos(\pi/(2M))$. If each final electric-edge reading is correct with probability $1-\epsilon$ and has additive error $+1$ or $-1$ with probability $\epsilon/2$ each, independently across edges and of the field, the amplitude multiplier of a single-power phase with index $n=\pm2^{L-1-a}$ for $0\le\epsilon<1/2$ is
\begin{equation}
\begin{aligned}
\mathcal R_L(\epsilon)&=\prod_{j=0}^{L-1}[1-\epsilon(1-\cos(2\pi2^j/M))]\\
&\ge (1-2\epsilon)^{1+\pi^2(4^{L-1}-1)/(3M^2)}.
\end{aligned}
\end{equation}
The last bound follows from concavity of $\log(1-\epsilon z)$ on $[0,2]$, taking the highest coefficient separately and summing the remaining squared coefficients. For $L\ge3$ the exponent is at most $1+5\pi^2/49$, so the amplitude bound does not vanish with size at a fixed $\epsilon<1/2$.

\section{Local thermal diagnosis}
\subsection{From global memory to a five-edge observable}
In the thermal model the initial phase-loss slope is $\bar a_b\Gamma_n$, where $\bar a_b$ is the Gibbs mean acceptance of one ordinary loop direction. To see this, let $Q$ be the reversible generator, with $e^{tQ}$ the conditional expectation of a future observable given the present field, and $\mathcal D_X(t)=\tfrac12\E_\pi|X(E_t)-X(E_0)|^2$. The Dirichlet form $-\langle W_n,QW_n\rangle_\pi$ (the equilibrium jump-weighted squared change, divided by two) gives $\mathcal D'_{W_n}(0)=\bar a_b\Gamma_n$; charge reversal and translation symmetry of $\pi_b$ make $\bar a_b$ independent of direction and position. Along the line of fields $E+\ZZ v$, where $v$ is one oriented unit plaquette circulation, the conditional probabilities are a discrete Gaussian proportional to $e^{-2b(j+c)^2}$. The conditional acceptance is $\sum_j\min(p_j,p_{j+1})=1-\max p_j$: unimodality makes the sum telescope on the two sides of a mode. At a maximum $p_j$, the two nearest terms satisfy $p_{j-1}+p_{j+1}\ge2e^{-2b}p_j$. Consequently
\begin{equation}\label{accept}
 \bar a_b\ge a_0(b)=\frac{2e^{-2b}}{1+2e^{-2b}}.
\end{equation}
For $b=1$, $a_0>0.213$. The same conditional-Gaussian argument gives $\bar a_b\le1-[2(1+e^{-4b}/(1-e^{-8b}))]^{-1}$, by centering the maximum at $|c|\le1/2$ and bounding the remaining Gaussian sum; at $b=1$ this is less than $0.510$.

For the storage phase selected in Theorem~\ref{thm:spectrum}, put $\widetilde W_n=W_n-\E_\pi W_n$, $V=\E_\pi|\widetilde W_n|^2$. A unit write at the selected plaquette has phase contrast $2\cos(\pi/(2M))$. The overlap $\sum_E\sqrt{\pi_b(E)\pi_b(E+v)}$ between the Gibbs distribution and its unit translate is at least $e^{-b}$ by Jensen's inequality and charge reversal. Applying the triangle inequality about $\E_\pi W_n$ and Cauchy--Schwarz to this overlap-weighted phase difference gives $V\ge V_0=e^{-2b}\cos^2(\pi/(2M))$. By the reversible spectral theorem and Jensen,
\begin{equation}
\frac{\langle\widetilde W_n,e^{tQ}\widetilde W_n\rangle_\pi}{V}\ge \exp(-t\bar a_b\Gamma_n/V)\ge\exp(-t\bar a_b\Gamma_n/V_0).
\end{equation}
Keeping the acceptance factor improves the guaranteed correlation time; at $b=1$ the upper bound $0.510$ makes it at least $1/0.510$ times the conservative estimate with factor one. For a selected single-power phase, write $c_x=n2^x\bmod M$ using the positive power-of-two representatives, or their negatives for its conjugate. Retain the five largest absolute weights (all edges for $L\le5$), and call the phase of their weighted edge sum $Z$. Write $O$ for the omitted integer sum, $w$ for its edge-weight vector, and $S_O=\norm{\operatorname{Proj}_{\operatorname{im}C^\mathsf{T}}w}^2$ for its squared projection onto the circulation subspace (discrete curls of face heights). Writing $C_Z(t)=\langle Z-\E_\pi Z,e^{tQ}(Z-\E_\pi Z)\rangle_\pi$, the Gibbs covariance satisfies
\[
 C_Z(t)\ge\left(\max\left\{0,\sqrt{\langle\widetilde W_n,e^{tQ}\widetilde W_n\rangle_\pi}-\norm{Z-W_n}_2\right\}\right)^2.
\] This follows by applying the contraction $e^{tQ/2}$ to the two centered observables. For $b=1$, retaining the five largest weights gives $\norm{Z-W_n}_2<0.1$ by the equilibrium projection bound below; when $L\le5$ all edges are retained and the approximation is exact. In fact, $\norm{Z-W_n}_2\le 2\pi\sqrt{S_O/b}/M$ follows from $|e^{i\theta}-1|\le |\theta|$ and the equilibrium variance bound in Appendix~\ref{app:local}. At $b=1$ and $0\le t\le(\log2)V_0/(\bar a_b\Gamma_n)$ the covariance is therefore at least $(\sqrt{V_0/2}-0.1)^2$. This is a stationary-memory guarantee, whereas the next construction chooses a phase for diagnosis.

\subsection{Identifying the two weak-source locations}\label{sec:diagnosis}
Consider $L=3k$, $k\ge3$, $r=\gamma/4^k$, with a strong ordinary source at $x=0$ of rate $\gamma$ and an extra weak source of rate $r$ at one of $+k,-k$. Other ordinary rates in the row vanish for now. This family ties the weak rate to the row length: during a time proportional to $1/r$, the number of strong proposals grows as $4^k$, while the strong phase increment relative to the full label scale decreases as $4^{-k}/2$. This balance permits the strong-source displacement to be bounded below the diagnostic threshold with the constants used here. For storage, $W_1$ is a slowest mode for each mirrored two-source profile (Appendix~\ref{app:mirror}). At $k=3$ the exact rates give lifetimes of approximately $3308.49/\gamma$ and $107.09/\gamma$, despite identical total rates and spatial rate autocorrelations. The ratio is asymptotic to $4^k/2$. The reflection asymmetry belongs to the oriented modular record: reflecting the noise while keeping its binary weights fixed changes the decay spectrum. The common internal update rates do not enter Eq.~\eqref{rates}. For diagnosis choose $n=2^{k-1}$ and use coefficients $c_x=n2^x\bmod M$ in their positive power-of-two representatives. Define the integer labels $I_n=\sum_xc_x E_v(x)\bmod M$ and $J_n=\sum_{x=2k-4}^{2k}c_x E_v(x)\bmod M$. These five edges have the five largest weights. Let $D=2^L$ (so $M=D-1$). The strong and positive weak source jump sizes are $A=2^{k-1}$ and $B=2^{2k-1}$; the negative weak source has shortest circular jump distance $C_*=D/2-1$. Internal composite updates preserve $I_n$; they can alter an individual edge or the truncated sum $J_n$. An isolated single-edge probe has no corresponding exact full-row cancellation. The small omitted sum is controlled by the stationary field law, not by the number of internal updates. The five-edge guarantee therefore controls interference from internal updates; a single edge may still carry useful information, as the numerical comparison demonstrates. The readout deliberately magnifies the weak source in the negative layout without amplifying the strong source to a comparable angle. Figure~\ref{fig:geom} shows the measurement geometry.

For the diagnostic phase, the omitted integer is $O=\sum_{x\,\text{omitted}}c_x E_v(x)$. Its distribution is controlled by the equilibrium law. With the weight vector and projection defined above, the lattice Gaussian bound (Appendix~\ref{app:local}) gives
\begin{equation}\label{tail}
 \begin{gathered}
\Prob(|O_t-O_0|>s)\le2\exp[-b(s+1)^2/(8S_O)],\\
S_O<D^2/4096,
\end{gathered}
\end{equation}
for integer $s\ge0$ and five retained edges (when there are no omitted edges, the tail probability is zero). In particular, this estimate uses neither independence of the two endpoints nor a bound on the common composite rates.

For both discrimination theorems below, the deterministic label tolerance $e=D/128$ means the circular distance between the reported combined label and the true label (phase-angle error at most $2\pi D/(128M)$, about $2.8^\circ$). In an integer-edge implementation, an isolated unit misread on any of the five measured edges changes the circular label by at least $D/32>e$. Thus the deterministic tolerance requires accurate integer readings or an accurate combined-phase measurement. Appendix~\ref{app:temp} gives a separate probability budget for sparse-source discrimination when static snapshots can be read repeatedly. The calibrated-background theorem uses the deterministic combined-label tolerance directly. Its proof uses worst-case errors without relying on cancellation.

\begin{theorem}[Sparse-source local discrimination]\label{thm:sparse}
Take the two layouts defined above, with strong source at $0$, weak source at $+k$ or $-k$, $r=\gamma/4^k$, no row background, $b=1$, independent exact Gibbs starts, and circular label error at most $D/128$ per snapshot. For every $L=3k\ge15$, the five-edge observable $J_n$ with $T=1/(20r)$ and $160$ independent two-snapshot trials distinguishes the two layouts with both errors below $5\%$, for arbitrary finite composite attempt rates shared by both layouts. The total trajectory observation time is $8/r$. At $L=9,12$ separate computer-verified exact-rational probability bounds give the same five-edge conclusion with the parameters in Table~\ref{tab:sparse}.
\end{theorem}
\begin{table}[!htbp]\centering\caption{Sufficient no-background protocols at $b=1$. $H$ is the circular hit threshold; the decision is negative layout if any hit occurs.}\label{tab:sparse}\small\renewcommand{\arraystretch}{1.25}\setlength{\tabcolsep}{5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}\toprule
$L$ & $\gamma T$ & $H$ & Trials & $\alpha$ bound & $\beta_{\rm err}$ bound\\\midrule
9 & 5 & 158 & 115 & 0.038079 & 0.043551\\
12 & 32 & 1160 & 75 & 0.025000 & 0.042777\\
$3k\ge15$ & $4^k/20$ & $17D/64$ & 160 & 0.033010 & 0.045670\\\bottomrule\end{tabular*}\end{table}
Here $\alpha$ denotes the probability of selecting $-k$ when the weak source is at $+k$, and $\beta_{\rm err}$ denotes the converse error. The proof and parameter details are given in Appendix~\ref{app:local}. At every fixed $b>0$ one can replace the five-edge window by a finite number $m=m(b)$ of highest-weight edges, independent of $L$ for sufficiently large $L$. If a static snapshot can be read repeatedly, a median of $n_{\rm rep}$ conditionally independent readings of each edge suppresses arbitrary reading errors when the correct-read probability exceeds one half. The binomial error budget is given in Appendix~\ref{app:temp}. The guarantee requires the same field value throughout each repeated-read sequence.

\section{The observation time imposed by background noise}
\subsection{Necessary time for full observations}
For two hypotheses with identical initial Gibbs law and the same common proposal channels, couple the trajectories until the first extra weak proposal. If none occurs across total observation time $\tau$, the paths coincide. Thus for any classification based even on complete field trajectories,
\begin{equation}\label{lb0}
\alpha+\beta_{\rm err}\ge e^{-2r\tau},\qquad \tau\ge\frac{\log 10}{2r}\quad (\alpha,\beta_{\rm err}\le0.05).
\end{equation}
A sharper coupling removes both extra weak sources to form a common stationary reference trajectory. Given its path, the accepted proposal capable of separating the hypotheses has intensity bounded by the sum of the candidate acceptance intensities. Jensen's inequality gives a no-separation probability at least $e^{-4r\bar a_b\tau}$: the expected sum over the two signs and candidate sites is $4\bar a_b$. This combines with Eq.~\eqref{lb0} to replace $2$ by $\min(2,4\bar a_b)$ in the necessary denominator. Both bounds apply to fixed total trajectory times.

Now let the two candidate sites share common background rate $\eta>0$ per direction; one site has the extra rate $r$. Other channels agree. Consider even the full accepted trajectory with physical jump-channel labels, not tags that reveal whether an event originated from background or extra source. For a reversible ordinary channel $j$, the conditional intensity is $\lambda_{\sigma,j}(E)=\rho_{\sigma,j} a_j(E)$ under hypothesis $\sigma\in\{+,-\}$, where $a_j$ is the Metropolis acceptance. The Kullback--Leibler (KL) divergence, also called relative entropy, measures how distinguishable two path distributions are. The path likelihood formula sums the log ratios of jump intensities and subtracts the integrated difference in total rates (the waiting-time contribution; see \cite{Pantazis}). It gives
\begin{equation}
 \begin{aligned}
D_{\KL}(P_+\|P_-)&=\E_+\int_0^\tau\sum_j\bigg[
\lambda_{+,j}\log\frac{\lambda_{+,j}}{\lambda_{-,j}}\\
&\hspace{3em}-\lambda_{+,j}+\lambda_{-,j}\bigg]\dd t\\
&=2\tau\bar a_b r\log(1+r/\eta).
\end{aligned}
\end{equation}
The equality uses stationarity and the common acceptance function: the two linear waiting-time terms cancel. The data-processing inequality states that keeping only the binary decision cannot increase relative entropy. Both errors at most $0.05$ therefore require KL divergence at least $0.9\log19$. Hence
\begin{equation}\label{lb_bg}
 \tau\ge \frac{0.9\log19}{2\bar a_b r\log(1+r/\eta)}\ge\frac{0.9\log19}{2\bar a_b}\frac{\eta}{r^2} .
\end{equation}
The two lower bounds together imply $\Omega((r+\eta)/r^2)$ when the background rates at the two candidate sites equal $\eta$ at fixed $b$; if the weak rate is exponentially small and the background fixed, the time grows as $16^k$ instead of $4^k$.

\subsection{A calibrated five-edge construction attains the time scale}
Suppose the common background may vary by site but has rate at most $\eta$ in each direction. A reference experiment can turn off the extra weak source while holding the common generator and observation mechanism fixed. The same Gibbs law and independent trials are used in both. Given the physical fields, both experiments use the same measurement and error rules, which depend neither on the source location being tested nor on the origin of a proposal. A short-time, large-jump statistic exploits the resulting equality in distribution between the reference and the unknown layout conditional on no extra weak proposal.
\begin{theorem}[Calibrated background discrimination]\label{thm:bg}
For the reference source at $0$ and reflected weak-source layouts at $\pm k$, with $L=3k\ge15$, $r=\gamma/4^k$, $b=1$, independent Gibbs starts, the preceding shared-background calibration assumptions and the label error bound of Theorem~\ref{thm:sparse}, take $T=1/[1000(r+\eta)]$ and let $H=D/4$. For each group (reference and unknown) take
\begin{equation}\label{N}
N=\left\lceil 2.6\times10^6(1+\eta/r)^2\right\rceil
\end{equation}
independent five-edge trials. Record the indicator that the circular two-snapshot label distance is at least $H$. Classify the unknown as the negative layout if its mean hit fraction exceeds the reference mean by $0.207rT$. Both error probabilities are below $5\%$ for arbitrary finite composite attempt rates shared by both layouts. Counting both groups, $\tau=2NT=O((r+\eta)/r^2)$.
\end{theorem}
Theorem~\ref{thm:bg} establishes that five-edge measurements attain the optimal order of total trajectory time when both candidate-site background rates equal $\eta$ and the remaining background rates are bounded by $\eta$. Its proof conditions on the extra proposal count and bounds the variance of a rare-event indicator (Appendix~\ref{app:bg}). The explicit sufficient sample size reflects conservative tail and variance bounds and the short interval $T=1/[1000(r+\eta)]$: at $\eta/r=10$ it is about $3.146\times10^8$ trials per group. The comparison in Fig.~\ref{fig:time} therefore gives a benchmark for improving finite-sample protocols, with the full-trajectory necessary bound and the local sufficient bound differing in their constants and in the information retained. Serial preparation of each independent state at cost $t_{\rm prep}$ adds $2Nt_{\rm prep}$, scaling as $(1+\eta/r)^2t_{\rm prep}$ for this construction; readout and reset costs are also separate from $\tau$. The bounds establish the trajectory-time order; the relative contributions of proof slack and information loss to the constant gap remain to be quantified. The sparse-source or uncalibrated weak-background constructions use much smaller sample bounds at small background. The numerical tests below isolate the local response.
\begin{figure}[!htbp]\centering\includegraphics[width=0.83\linewidth]{time_scaling.pdf}\caption{Normalized trajectory time $r\tau$ versus background ratio $\eta/r$ at $b=1$. The geometry fixes $r=\gamma/4^{L/3}$; varying $\eta/r$ at fixed $r$ isolates the background crossover from the imposed size dependence of $r$. The lower curve uses $\bar a_1<0.510$ and the full-trajectory bounds; the upper curve uses the calibrated protocol including reference trajectories. The dotted line is the zero-background sufficient benchmark, shown only for comparison. Plot generated from the analytical bounds using AI-assisted code (see AI Use Disclosure).}\label{fig:time}\end{figure}

\medskip\noindent\textbf{Unknown background.} If the spatial background is unknown and arbitrary up to $\eta\ge r$, put background rate $r$ at the opposite candidate site in each hypothesis and zero at its own candidate site. Both total rates then equal $r$ at both sites. With identical other channels and initial laws, the two physical trajectories have identical distributions, so their classification errors sum to one. Independent calibration or source-specific event labels change this inference problem.

\section{Two-dimensional thermal calculations}
We simulate the full two-dimensional reversible integer-height model. The energy is $H_E/U=\tfrac12\sum_{\langle i,j\rangle}(h_i-h_j)^2$. For $s_i=(\mathcal A h)_i$, with $\mathcal A$ the torus Laplacian, energy changes for the positive ordinary and composite moves in units $U$ are $s_i+2$ and $2s_i-s_{i+1}+12$ respectively; inverse moves reverse the linear term. The code maintains the Laplacian incrementally and checks the direct energy difference and exact modular conservation of each composite move. The independent-clock continuous-time proposal process is simulated with exponential waiting times. Ordinary off-row updates, which preserve the measured label, have rate $r$ per site and direction in both layouts. Initial configurations are sampled by multiple full-lattice Markov chain Monte Carlo (MCMC) chains targeting the Gibbs law. The finite-chain sampling diagnostics and descriptive errors are reported below; the exact trial-count guarantees use independent Gibbs preparations and are established analytically. The fixed-seed programs and verification procedures accompany the numerical records in the Supplemental Material.

For $L=9$, $n=4$, $T=5/\gamma$, $b=1$, no extra background, the five-edge readout yields the phase losses and threshold counts in Table~\ref{tab:mc}. Here $\kappa$ denotes the composite attempt rate per direction at every plaquette. For a unit-modulus phase the squared-change statistic $\mathcal D_X(T)$ equals the mean cosine loss. We denote its local five-edge value in each source layout by $\mathcal D_\pm$, the mean loss $1-\cos(2\pi d/M)$ of the measured phase in each source layout, where $d$ is the circular difference of the two local labels. At $L=9$, $H=158$ and $e=4$: a true distance at least $H-2e=150$ is a possible hit in the positive layout, and at least $H+2e=166$ is a guaranteed hit in the negative layout under the worst allowed label errors. Table~\ref{tab:mc} uses these respective thresholds. The ordinary and composite Gibbs acceptance estimates are approximately $0.322$ and $0.0134$. At $\kappa/\gamma=100$ these equilibrium estimates give a mean accepted-rate ratio of about $4.2$ per directional channel. The observed separation persists at high internal attempt rates. The positive-layout loss also grows as internal updates decorrelate the omitted label: stationarity gives $\operatorname{Var}(O_T-O_0)=2\operatorname{Var}_{\pi}(O)-2\operatorname{Cov}(O_T,O_0)$. This contribution to local phase fluctuations can grow as the covariance falls, while the equilibrium variance bounds its scale. It need not saturate at the independent-endpoint value, and the phase loss also includes ordinary jumps. We test the covariance mechanism below using the archived full-row snapshots.
\begin{table}[!htbp]\centering\caption{$9\times9$ thermal trajectories with 12 MCMC chains. Phase losses are mean $\pm$ chain-mean standard error; counts are possible positive-layout hits and guaranteed negative-layout hits under the label-error budget. Sample size is per layout. The highest-rate case uses 768 trajectories with more composite proposals per trajectory.}\label{tab:mc}\small\renewcommand{\arraystretch}{1.25}\setlength{\tabcolsep}{5pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}\toprule
$\kappa/\gamma$ & Samples & $\mathcal D_+$ & $\mathcal D_-$ & \shortstack{Possible\\$+$ hits} & \shortstack{Guaranteed\\$-$ hits}\\\midrule
0.005&3072&$0.00327\pm0.00028$&$0.08857\pm0.00710$&0&136\\
1&3072&$0.00487\pm0.00028$&$0.08936\pm0.00575$&0&135\\
10&3072&$0.00693\pm0.00041$&$0.08499\pm0.00772$&0&126\\
100&768&$0.00771\pm0.00084$&$0.11637\pm0.01807$&0&43\\\bottomrule\end{tabular*}\end{table}
For $L=15$, $n=16$, we investigate stronger backgrounds using trajectories conditioned on zero or exactly one extra proposal. The single proposal has uniform time in $[0,T]$ and random sign, with ordinary Metropolis acceptance. Six MCMC chains yield 768 starts per group, with four parameter conditions and three groups (9,216 trajectories). Figure~\ref{fig:cond} shows how the weak proposal produces a local signal relative to the reference. At $\eta/r=100$, the one-proposal probability is about $1.98\times10^{-5}$, so these fractions quantify conditional response; measuring the unconditional classification error requires sampling the true proposal probabilities. The Supplemental Material records the corresponding unconditioned tests and their statistical resolution.
\begin{figure}[!htbp]\centering\includegraphics[width=\linewidth]{conditional_hits.pdf}\caption{Conditional hit fractions at $L=15$, $b=1$, $T=1/[1000(r+\eta)]$, with 768 starts per conditional group. The row background is $\eta$ at each site. The legend counts either zero or one extra weak proposal. Hits use the nominal threshold $H=D/4$. Panel (b) resolves the near-zero reference and positive-layout fractions. Error bars are chain-mean standard errors. Plot generated from numerical data in the Supplemental Material using AI-assisted code (see AI Use Disclosure).}\label{fig:cond}\end{figure}

\subsection{Single-edge comparison at fast internal update rates}
To distinguish the contribution of the weighted readout from that of a probe near the negative candidate, we compare the five-edge phase with the phase using only its highest-weight edge, $x=2k$, with weight $D/2$. At $L=9$, $b=1$, $\gamma T=0.5$, we condition on exactly one extra weak proposal (uniform time, random sign, ordinary Metropolis acceptance) and use the same field snapshots for the two measurements. Both readouts use the nominal threshold $H=158$ and exact integer edge readings. For rates from zero to $100\gamma$ we use six Gibbs-targeting chains, 1600 burn-in sweeps, 60 sweeps between saved states and 96 states per chain. At $1000\gamma$ a separate fixed-size run uses twelve fresh chains, 2000 burn-in sweeps and 96 saved states per chain at the same spacing. Evolution random streams are distinct across layouts, which share the initial-state bank.

Figure~\ref{fig:single}(a) displays the negative-minus-positive conditional hit fraction. For each contrast we use the larger of the chain-mean standard error and the pooled standard error of the matched-start differences. These descriptive error estimates account for variation between chains and matched starts. At $100\gamma$ the five-edge and single-edge contrasts are $0.306\pm0.019$ and $0.220\pm0.022$, respectively. At $1000\gamma$ the twelve-chain calculation gives $0.313\pm0.014$ and $0.240\pm0.016$. This calculation records $2{,}519{,}724$ accepted composite updates among $186{,}632{,}488$ composite proposals, giving an empirical acceptance of $0.01350$. Combining this with the ordinary equilibrium acceptance estimate $0.32196$ from its initial-state bank gives an estimated per-channel accepted-rate ratio of $1000(0.01350)/0.32196\simeq42$. The archived counts and equilibrium acceptance estimates reproduce this conversion. For the five-edge readout without row background, let $p_{-,1}$ denote the hit probability given one extra proposal at $-k$, and $p_0$ the reference hit probability with no extra proposal. Coupling the two paths gives $p_{-,1}\le \bar a_1+p_0$ because the paths agree whenever the inserted proposal is rejected. Applying the omitted-label tail at $L=9$ with $s=100$ and the strong-source count bound at $\gamma T=0.5$ gives $p_0\le 2\Prob\{\operatorname{Pois}(0.5)\ge15\}+2e^{-101^2/(8\cdot27.4)}<5\times10^{-17}$ for exact equilibrium starts. The comparison with $\bar a_1$ is thus meaningful at the population level, while finite samples fluctuate.

Panel (b) resolves the main advantage: the five-edge readout has no observed positive-layout hits at any tested rate, while the single-edge readout has 140 of 1152 ($12.15\%$) at $1000\gamma$. Panel (c) uses the matched-readout difference of contrasts and gives $0.064\pm0.014$, $0.085\pm0.017$, and $0.073\pm0.014$ at $10\gamma$, $100\gamma$ and $1000\gamma$, respectively. The single edge remains informative, but the weighted combination better rejects nuisance changes. In the positive layout, the empirical correlation between $O_0$ and $O_T$ decreases from 0.949 at zero composite rate to 0.573 at $100\gamma$ and 0.382 at $1000\gamma$, consistent with the covariance mechanism above; the endpoints remain correlated. The six rate conditions shown in Fig.~\ref{fig:single} comprise 8064 conditional trajectories. Additional smaller-sample results and their data are retained in the Supplemental Material.
\begin{figure}[!htbp]\centering\includegraphics[width=\linewidth]{readout_comparison.pdf}\caption{Conditional one-proposal test at $L=9$, $b=1$, $\gamma T=0.5$. The plotted $p_-$ and $p_+$ denote the conditional fractions for one extra proposal, estimating $p_{-,1}$ and $p_{+,1}$, respectively. (a) Hit contrast; (b) positive-layout hit fraction; (c) five-edge minus single-edge contrast from the same field data. Displayed errors are the maximum of chain-mean and pooled matched-start standard errors, or their single-group analogues, and summarize finite-chain statistical variation. Each rate uses 576 starts per layout, except $1000\gamma$ with 1152. The horizontal acceptance estimate in (a) is from the twelve-chain equilibrium bank. Plot generated from numerical data in the Supplemental Material using AI-assisted code (see AI Use Disclosure).}\label{fig:single}\end{figure}

\subsection{Temperature and localization tradeoff}
The equilibrium integer-height law is the two-dimensional discrete Gaussian model. Its numerical roughening temperature is approximately $1/b=0.755(3)$ in our normalization \cite{Evertz}. To examine both sides of this temperature, we sample equilibrium fields at $b=0.5,0.8,1,1.2,1.325,1.5,2$ on $L=9,15,21$, using six chains and 96 saved configurations per chain for each point (12096 configurations in total). We estimate the ordinary acceptance and the root-mean-square omitted label $O/D$ for the five-edge window. For example, at $L=15$ increasing $b$ from 0.5 to 2 decreases mean acceptance from 0.484 to 0.0636 and the omitted-label RMS from 0.0151 to 0.00455. Thus lower temperature improves the equilibrium truncation error while suppressing the events needed for diagnosis. Even on the rough side of the reported transition, where long-wavelength height fluctuations grow, the omitted label is a geometrically weighted sum of local height gradients. The projection estimate in Eq.~\eqref{tail} bounds its normalized variance uniformly in size at every fixed $b>0$. The sufficient window width from the general construction in Appendix~\ref{app:temp}, computed from its uniform tail-probability bound, gives a size-independent prescription for sufficiently large $L$ at fixed temperature. At $b=1$, the uniform tail allocation in panel (c) yields six edges, while the sharper sparse-source probability bound uses five. Across the 21 conditions, the integrated autocorrelation times for energy, ordinary acceptance, height variance and squared omitted label are estimated from pooled within-chain correlations, summing successive lag pairs until the first nonpositive pair (maximum lag 24). The estimates range from 1 to 2.81 saved-state intervals (spacing 60 sweeps). At $b=1.5,2$ the maxima over the four observables are at most 2.81 and 1.30, respectively. These diagnostics quantify residual correlations in the sampled fields. The complete configurations and diagnostics accompany the simulation records.
\begin{figure}[!htbp]\centering\includegraphics[width=\linewidth]{temperature_scan.pdf}\caption{Temperature scan: (a) ordinary Metropolis acceptance and its rigorous lower bound, (b) normalized omitted-label RMS, and (c) a sufficient window width from the tail allocation in Appendix~\ref{app:temp} for sufficiently large $L$. Points summarize six chains of 96 configurations each; standard errors in (b) propagate the variation of chain means of $(O/D)^2$ through the square root. The vertical dotted line marks the reported roughening temperature. Plot generated from numerical data in the Supplemental Material using AI-assisted code (see AI Use Disclosure).}\label{fig:temperature}\end{figure}

\FloatBarrier
\section{Scope and radix dependence}
The two-dimensional equilibrium projection in Eq.~\eqref{tail} uses the restriction to fields generated by height circulations and improves the coefficient in the omitted-label bound. For sparse sources the unprojected norm bound suffices for the uniform protocol at $k\ge5$. We use the sharper projection for the $L=9,12$ protocols and for the calibrated-background constants. Equation~\eqref{rates} gives the exact modular decay spectrum for the state-independent jump model. In the reversible finite-temperature model, acceptance depends on the field configuration; the same coefficients determine the initial Dirichlet-form slope $\bar a_b\Gamma_n$ and do not give an exact thermal spectrum. The diagnostic theorems apply to the reflected-source family $L=3k$, $r=\gamma/4^k$ specified in Section~\ref{sec:diagnosis}. Other weak-rate scalings require separate control of the strong-source phase displacement. The optimality results concern the choice of storage phase and the order of diagnostic observation time. The five-edge construction provides an explicit sufficient readout. A physical implementation would realize the composite circulation as a single accepted or rejected update with the specified rates.

The weighted selector is special to radix two. In the radix-$q$ generalization replace the internal move by $P_{x,y}^{q}P_{x+1,y}^{-1}$ and the row weights by $q^x$. For $q\ge3$ the largest height-reference-invariant modulus is $M_q=(q^L-1)/(q-1)$, and the edge phase must be formed as
\begin{equation}
 \exp\!\left[\frac{2\pi i n}{q^L-1}\sum_x q^x(E_v(x)-E_v^{(0)}(x))\right],
\end{equation}
not by division after modular reduction. At $L=4$ let $\gamma_0=\gamma_2=\gamma$, others zero. The phase $n=q+1$ has rate $8\gamma\sin^2(\pi(q+1)/M_q)$, strictly less than every single-power character. The smallest single-power rate is $4\gamma[\sin^2(\pi/M_q)+\sin^2(\pi q^2/M_q)]$; the inequality follows from $2z/\pi\le\sin z\le z$ on $[0,\pi/2]$ and $q^2/(q+1)\ge9/4>\pi/\sqrt2$. Thus the selector is not a generic consequence of exponential weights.

\section{Conclusion}
At fixed total noise, the lifetime of a modular phase depends on where the noise acts. For state-independent symmetric jumps, a single noisy site maximizes the longest lifetime and uniform noise minimizes it. Their ratio grows as $4^L/L$ and already reaches $4{,}996.28$ at $L=9$. A uniform component of just $10\%$ caps this ratio at ten, however large the row. Thus a large gain from concentrating noise requires control of the weak noise spread over the rest of the row. The sitewise comparison identifies all phases that realize the longest lifetime for a given profile.

In both reflected layouts, index one minimizes the decay rate. For diagnosis we use index $2^{k-1}$, which turns a weak jump at $-k$ into nearly half a turn. With independent Gibbs starts at $b=1$, five consecutive edges suffice to distinguish the two positions under the stated accuracy and rate assumptions. Exact cancellation on the full row and an equilibrium bound on the discarded edges explain why the guarantee survives fast internal dynamics.

Calibration determines what can be inferred in the presence of background noise. For $L=3k$, $k\ge5$, $r=\gamma/4^k$ and common background rate $\eta$ at both candidates and at most $\eta$ elsewhere, the two groups together require trajectory time of order $(r+\eta)/r^2$. The full-trajectory bound fixes the order, leaving room to reduce the number of preparations and readouts. If an unknown background can supply the missing rate $r$ at the opposite site, the two layouts can produce identical physical paths in distribution. In that case observing longer cannot recover the location. A practical next question is how much the trial count can be reduced by using the measured phase differences before thresholding them.

\appendix
\section{Proof of the exact selector}\label{app:spectrum}
Every nonzero residue has a cyclic nonadjacent signed-binary expansion $n=\sum_{j=1}^{m_{\rm nz}}\epsilon_j2^{s_j}\bmod M$, with $\epsilon_j\in\{-1,1\}$ and nonadjacent occupied cyclic positions and $m_{\rm nz}$ nonzero digits \cite{Preparata,Clark}. A direct construction is as follows. Rotate and, if necessary, complement an $L$-bit representative containing an equal adjacent pair so that it begins with $00$. Its value $\nu$ then satisfies $0<\nu<2^{L-2}$. The ordinary signed nonadjacent algorithm subtracts at each odd step the sign congruent to that integer modulo four and divides by two, and divides even steps by two; the terminal one is a positive digit. With largest exponent $s$, the tail magnitude is at most $2^s/3$, hence $\nu\ge2^{s+1}/3$ and $s\le L-2$. For $L=3$, $\nu=1$ and the sole exponent is zero; for larger $L$, $s\le L-2$ and the unoccupied last position prevent adjacency across the seam. The resulting expansion is cyclically nonadjacent. Undo the rotation and sign. A cyclic word without equal neighbors is alternating and already nonadjacent.

Fix a coordinate $x$. After multiplying the expansion by $2^x$, sort unsigned phase fractions $c=c_1>c_2>\cdots>c_{m_{\rm nz}}$; cyclic nonadjacency gives $c_{j+1}\le c_j/4$. Let $v(t)=\sin^2(\pi t)$ and $t=\operatorname{dist}(\sum_j\epsilon_j c_j,\ZZ)$. For $m_{\rm nz}\ge2$ we show $v(t)>m_{\rm nz}^{-1}\sum_j v(c_j)$. If $c\le1/3$ the absolute sum is below $1/2$. For $m_{\rm nz}=2$ it is at least $3c/4$, giving $v(t)\ge9v(c)/16$ by concavity of sine; the digit average is at most $(1+\pi^2/108)v(c)/2<9v(c)/16$, using $\sin(\pi c)\ge(3\sqrt3/2)c$. For $m_{\rm nz}\ge3$, $t\ge2c/3$ gives $v(t)\ge4v(c)/9$, while the average is at most $(1+\pi^2/60)v(c)/3<4v(c)/9$, since $\sum_{j>1}c_j^2\le c^2/15$ and $\sin(\pi c)\ge2c$. If $c>1/3$ it is the highest binary fraction; $m_{\rm nz}\ge2$ implies $L\ge4$ and $1/2<c\le8/15$. For $m_{\rm nz}=2$ the signed absolute sum lies in $[3c/4,5c/4]$, so $v(t)\ge3/4$, exceeding the average $[1+\pi^2(2/15)^2]/2$. For $m_{\rm nz}\ge3$ the absolute sum lies in $[2c/3,4c/3]$, so $v(t)>1/2$ while the average is at most $[1+\pi^2(8/15)^2/15]/3<1/2$.

The strict inequality at every coordinate, multiplied by $4\gamma_x$ and summed, implies $\Gamma_n>m_{\rm nz}^{-1}\sum_j\Gamma_{2^{s_j}}$ whenever some rate is positive and $m_{\rm nz}\ge2$. Thus only signed single powers minimize. Substitution gives $S(a)$. Since $\sin(\pi z)/z$ decreases for $0<z<1$, the ratio $K_d/4^{-d}$ lies between $4\cos^2(\pi/(2M))$ and $\pi^2/(1-2^{-L})^2$, proving Theorem~\ref{thm:spectrum}.

\section{Exact storage mode for the mirror pair}\label{app:mirror}
Let $u=2^k$, $y=\pi/(u^3-1)$ and $g(z)=\sin^2z$. In units of $4\gamma$, the rates of the two layouts are $\Xi_\ell(n)=g(ny)+u^{-2}g(\ell ny)$, $\ell=u,u^2$. Restrict by conjugation to $1\le n\le(M-1)/2$. For $\ell=u$, $\Xi_u(1)\le2g(y)$ by $|\sin uz|\le u|\sin z|$, while $n\ge2$ gives $g(ny)\ge g(2y)>2g(y)$. For $\ell=u^2$ and $k\ge3$, if $2\le n\le u-2$, both $nu^2$ and $M-nu^2$ exceed $u^2$, so the second term is at least its value at one and the first term strictly increases. For $n=u-1$ the circular residue distance is $u^2-1$. The decrease in the second term is at most $2y^2$ by $g'(z)\le2z$, while the first increases by at least $[4(u-1)^2/\pi^2-1]y^2>2y^2$. For $n\ge u$, monotonicity of $g$ on $[0,\pi/2]$ and nonnegativity of the second term give $\Xi_{u^2}(n)\ge g(uy)$. It suffices to show $g(uy)>g(y)+u^{-2}g(u^2y)$. Iterating $g(z)-g(2z)/4=g(z)^2$ gives
\[
\begin{aligned}
g(uy)-u^{-2}g(u^2y)&\ge \frac4{u^2}\sin^4(u^2y/2)\\
&\ge\frac{16u^6y^4}{\pi^4}>y^2\ge g(y).
\end{aligned}
\]
The middle inequality uses $u^2y/2\le\pi/4$ and $\sin z\ge2\sqrt2z/\pi$ on that interval; the strict bound uses $u^3 y>\pi$. Thus $n=1$ minimizes both rates. Expanding $\sin$ in their exact expressions gives $\Gamma_1^-/\Gamma_1^+\sim u^2/2=4^k/2$. Adding a uniform ordinary floor adds the same rate to all single-power characters, so Theorem~\ref{thm:spectrum} preserves this minimizer.

\section{Thermal localization and sparse-source proof}\label{app:local}
The zero-sector field lattice lies in $\operatorname{im}C^\mathsf{T}$. Completing the square and applying Poisson summation shows that the shifted Gaussian partition function is at most the unshifted one: all Fourier coefficients of the dual Gaussian are nonnegative. Hence $\E_\pi e^{u O}\le e^{u^2 S_O/(2b)}$. Cauchy--Schwarz on the two stationary endpoints gives $\E e^{u(O_T-O_0)}\le e^{2u^2 S_O/b}$. Optimization in $u$ proves the first part of Eq.~\eqref{tail}. To bound $S_O$, in Fourier momenta $k_x,k_y$ set $\ell_x=4\sin^2(\pi k_x/L)$, $\ell_y=4\sin^2(\pi k_y/L)$. Projection of the one-direction edge field onto the circulation subspace has weight $\ell_x/(\ell_x+\ell_y)$ (zero mode set to zero). Row support means uniform transverse Fourier weights, so its multiplier averaged over $k_y$ is bounded by the average of $4/(4+\ell_y)\le1-\ell_y/8$. Since the mean $\ell_y$ is two, $S_O\le3\norm{w}^2/4$. With five retained edges $\norm{w}^2< D^2/(3\cdot4^5)$, yielding the stated uniform bound. For finite $L$ an exact projection follows from a grounded torus Laplacian solve with right-hand side $Cw$; for $L=9,12$ the respective exact values are $464552/16983$ and $17742581/10080$.

Write $e=D/128$. For a hit threshold $H$ and omitted difference budget $s$, in the positive layout, on the event $|O_T-O_0|\le s$, a hit requires $AX+BY\ge H-s-2e$ in at least one sign direction, where $X,Y$ count ordinary strong and weak proposals, distributed as $\mathrm{Pois}(\gamma T)$ and $\mathrm{Pois}(rT)$. Accepted counts are bounded by proposal counts; independence of acceptances is unnecessary. In the negative layout, require exactly one weak proposal, its acceptance, and each sign of strong proposals at most $B_0$. Then the full circular displacement is at least $C_*-AB_0$. Condition only on the unsigned weak clock and its time: the remaining symmetric Metropolis kernels preserve the Gibbs law, so the acceptance lower bound is Eq.~\eqref{accept}. Use the union bound for strong-source counts and subtract the omitted tail unconditionally. Let $p$ and $q$ be the per-trial hit probabilities under the positive and negative layouts, respectively. With $\delta$ denoting the bound in Eq.~\eqref{tail}, this gives
\begin{align}
 p&\le2\Prob(AX+BY\ge H-s-2e)+\delta,\\
 q&\ge 2rT e^{-2rT}[a_0-2\Prob(X>B_0)]-\delta,\\
C_*-AB_0-s-2e&\ge H.
\end{align}
For $k\ge5$ take $\gamma T=4^k/20$, $s=5D/32$, $H=17D/64$, $B_0=4^k/8-1$. Then $AB_0+2B<H-s-2e$ and $C_*-AB_0-s-2e\ge H$. The projection estimate gives $\delta\le2e^{-25/2}\le2e^{-75/8}$; the looser right-hand bound suffices for the displayed probability bounds. Combine this bound with the strong tail bound $3^{52}/2^{128}$ and the weak tail bound $\Prob(Y\ge3)<2.007\times10^{-5}$. The strong tail follows by exponential Markov with $2^X$, writing $j_k=4^{k-5}$ and threshold $128j_k$; the weak tail follows from a geometric bound on successive Poisson terms. For 160 independent trials the false-positive probability is at most $1-(1-p)^{160}$ and the false-negative probability at most $(1-q)^{160}$. The exact rational exponential and Poisson bounds yield Table~\ref{tab:sparse}. For $L=9$ use $(s,H,B_0)=(45,158,11)$ and for $L=12$ use $(350,1160,59)$ with their exact projection upper bounds $27.4,1761$ and the times in the table. Direct Poisson decomposition over $Y$ gives the other two rows. Exact rational certificates are archived separately.

\section{Temperature, measurement and weak-background extensions}\label{app:temp}
For any fixed $b>0$, $m$ retained highest-weight edges give $S_O<D^2/(3\cdot 4^m)$. The tail for $s=5D/32$ is therefore bounded by $\delta_m=2\exp[-(75/8)b4^{m-5}]$. With $rT=1/20$, use the parameter choice of Appendix~\ref{app:local} and take a sufficiently large $k$ so that strong and weak proposal tails are each arbitrarily small (for the latter the cutoff can be $2^{k-4}$). If each edge can be read repeatedly while fixed, a median of an odd number $n_{\rm rep}$ of reads with independent conditional error probability at most $\epsilon<1/2$ fails with probability at most $B_{n_{\rm rep}}=\Prob(\operatorname{Bin}(n_{\rm rep},\epsilon)\ge(n_{\rm rep}+1)/2)$. Add $2m B_{n_{\rm rep}}$ to the positive error budget and subtract it from the negative hit lower bound. No independence across edges within a trial is needed; independence across trials including their measurement mechanism is needed. Choose $N=\lceil3.1/(0.1e^{-0.1}a_0)\rceil$, $m,n_{\rm rep}$ so each of the omitted and reading-error budgets is at most $1/(100N)$, and sufficiently large $k$ so both proposal tails are at most $1/(200N)$. Then $Np\le0.04$, $Nq>3$, and the two error guarantees follow. The five-edge example uses a separate check of the combined error budget. The certificate tests $Np<0.05$ and $Nq\ge3$ directly, allowing a larger share of the error for omitted edges. Thus $b=1$, $\epsilon=0.1$, $L\ge15$ admit $m=5$, $n_{\rm rep}=19$, $N=161$ with error bounds $0.040102$ and $0.046445$ in the archived rational certificate.

A small ordinary background can also be tolerated without a reference. For $k\ge5$, $b=1$, use $rT=1/20$, the threshold $17D/64$, omitted budget $5D/32$, background budget $D/64$, and strong cutoff $3\cdot4^k/32-1$. If the background rate per direction is at most $c r$, its weighted total absolute proposal displacement exceeds the budget with probability at most $3c/5+8(c/10)^2$. Indeed the six highest weights give the union term; the remaining normalized weights are at most $1/2$ and sum below one, so applying the exponential moment to twice the normalized displacement with base $10/c$ gives the second term. Together with Eq.~\eqref{tail} and the preceding proposal-count argument, the exact probability certificates allow $c=0.0004$, 160 trials, any hit, errors $0.045652,0.046305$; or $c=0.01$, 5000 trials, at least 46 hits, errors $0.030217,0.020521$. In the latter case use binomial exponential moments on the respective two tails. These protocols require no upper bound on common finite composite rates and retain the original combined label-error allowance, but do not include the separate median correction budget.

\section{Proof of calibrated background theorem}\label{app:bg}
Let $\lambda=rT\le 0.001$, $\mu=\eta T\le 0.001$, and take $H=D/4$, omitted budget $s=D/8$, background budget $z=5D/64$, $B_0=4^k/32-1$. Conditional on zero or exactly one extra weak proposal (and its time, not its sign or acceptance), both endpoints have Gibbs marginals by stationarity of each symmetric proposal kernel. Bound the omitted event by $2e^{-8}$ using Eq.~\eqref{tail}. The strong source in either sign has $X\sim\operatorname{Pois}(\gamma T)$, with $\gamma T\le1.024j_k$ and $B_0+1=32j_k$, $j_k=4^{k-5}\ge1$. Exponential Markov gives $\Prob(X>B_0)\le9/2^{32}$. For the background, the highest three weights give probability at most $6\mu$ of any proposal. Normalize the remaining weights by $D$, so $w_i\le1/16$ and $\sum_iw_i<1/8$. For $Y=\sum_iw_iN_i$, where $N_i$ are independent background Poisson counts for both signs of mean at most $2\mu$, if $Y>5/64$, then $\sum_iw_i^2N_i\le Y/16$ and $Y^2-\sum_iw_i^2N_i\ge Y(Y-1/16)>5/4096$. Its expectation is $(\sum_iw_i\E N_i)^2\le(\mu/4)^2$, so the probability of this remaining bad event is at most $(256/5)\mu^2$. The three bad-event types together have conditional probability bounded by
\begin{equation}
 \delta=2\cdot9/2^{32}+2e^{-8}+6\mu+(256/5)\mu^2<0.00673.
\end{equation}
On their complement, the reference cannot hit; nor can the positive layout with one extra proposal, since $AB_0+B+s+z+2e<H$. The negative layout with one accepted extra proposal must hit, since $C_*-AB_0-s-z-2e\ge H$. These inequalities follow from $AB_0=D/64-A$, $B\le D/64$, $e=D/128$ for all $k\ge5$. Let $\sigma\in\{+,-\}$ label the hypothesis and $p_0$ denote reference hit probability and $p_{\sigma,1}$ the one-extra-proposal conditional probability. The bounds are $p_0,p_{+,1}\le\delta$, $p_{-,1}\ge a_0-\delta$. With $q_1=2\lambda e^{-2\lambda}$ and $v=\Prob(\operatorname{Pois}(2\lambda)\ge2)\le2\lambda^2$, the unconditional hit probability is
\begin{equation}
 p_\sigma=e^{-2\lambda}p_0+q_1p_{\sigma,1}+v p_{\sigma,\ge2}.
\end{equation}
Here the zero-count contribution equals the reference by the common observation kernel; the multiple-count conditional probability lies in $[0,1]$. Using $e^{-2\lambda}-1=-q_1-v$, subtract $p_0$ from the mixture. Using $a_0>0.213$ and $e^{-2\lambda}\ge1-2\lambda$ gives
\begin{equation*}
\begin{aligned}
p_+-p_0&\le0.01546\lambda,\\
p_--p_0&\ge0.39826838\lambda.
\end{aligned}
\end{equation*} The decision threshold $0.207\lambda$ has margin greater than $0.19\lambda$ on each side.

Pair independent observations from the two groups, including independent realizations of any stochastic measurement errors across trial pairs. The difference of their binary indicators lies in $[-1,1]$, with variance at most $p_\sigma+p_0\le2\delta+2\lambda\le0.01546$. Its centered absolute value is at most two. One-sided Bernstein bounds each decision error by
\begin{equation}
 \exp\left[-\frac{N(0.19\lambda)^2}{2(0.01546)+(4/3)(0.19\lambda)}\right].
\end{equation}
With Eq.~\eqref{N} the exponent exceeds 3 by exact rational comparison. Since $e^{-3}<0.05$, this proves Theorem~\ref{thm:bg} and its time claim.

\section*{Funding}
No funding was received for this study.

\section*{Author contributions}
Rongzhen Dai directed the research, selected the research questions, developed the study and led the writing. The author is responsible for the scientific content and approval of the manuscript.

\section*{Data Availability}
The Supplemental Material \cite{Reproduction} contains the calculation programs, exact-rational probability checks, fixed random seeds, individual trajectory records, numerical summaries and figure-generation code supporting this study. No experimental data were used.

\section*{Conflicts of Interest}
The author declares no competing interests.

\section*{Acknowledgements}
\subsection*{AI Use Disclosure}
OpenAI ChatGPT (GPT-6.2), OpenAI Codex, and Google Gemini assisted with mathematical exploration, literature searches, exploratory analysis, manuscript drafting and language editing, code development (including plotting), and numerical checks. The author has verified the main conclusions, analytical methods, and computational procedures and takes responsibility for the manuscript and its scientific interpretation.

\input{supplement.tex}

\clearpage
\noindent\textit{Public preprint and associated materials:} \url{https://doi.org/10.5281/zenodo.25148817}. The text and supplementary analyses above are compiled from the corresponding source files.
\end{document}

%% file: supplement.tex
\clearpage
\begingroup
\section*{Additional numerical results (Supplemental Material)}
\setcounter{section}{0}
\renewcommand{\thesection}{S\arabic{section}}
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{S.\arabic{section}}\fi
\setcounter{subsection}{0}
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{S.\arabic{subsection}}\fi
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{S.\arabic{equation}}\fi
\setcounter{figure}{0}
\renewcommand{\thefigure}{S\arabic{figure}}
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{S.\arabic{figure}}\fi
\setcounter{table}{0}
\renewcommand{\thetable}{S\arabic{table}}
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{S.\arabic{table}}\fi

At kappa/gamma = 1000, the smaller six-chain sample of 288 starts per layout yielded conditional contrasts 0.354 +/- 0.028 (five edges) and 0.274 +/- 0.032 (one edge). The twelve-chain sample of 1152 starts per layout gives 0.313 +/- 0.014 and 0.240 +/- 0.016. Both datasets and descriptive uncertainties are retained in readout\_statistics.json, temperature\_readout\_results.json, and the respective trajectory directories. readout\_comparison\_all\_samples.pdf shows both sets. At this rate the open markers represent 288 starts per layout and the filled markers represent 1152. The plotted p-minus and p-plus are conditional hit fractions given one extra proposal, as in Figure 4. The primary Figure 4 uses six specified conditions, comprising 8064 trajectories, and does not pool the smaller high-rate sample.

The unconditioned higher-background simulations at longer intervals did not reliably resolve the small layout difference; background\_tests/ contains these trajectories and summaries. The zero/one-proposal conditional simulations in calibrated\_tests/ measure conditional response and complement the unconditional probability bounds.
\begin{figure}[!htbp]\centering\includegraphics[width=0.95\linewidth]{readout_comparison_all_samples.pdf}\caption{Additional readout comparison from the published Supplemental Material archive.}\end{figure}

\clearpage
\endgroup